\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F52}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PBD}{\mathrm{PBD}}
\newcommand{\Q}{Q_{1(6)}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Pairwise balanced designs with prime power\\[4pt]
block sizes congruent to 1 modulo 6:\\[4pt]
six of the possible exceptions\par}
\vspace{9pt}
{\large Christopher Nelson}\\[2pt]
Multitude Observatory - Multipass AI LLC\\
{\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\end{center}
\begin{abstract}
Let $\Q$ be the set of prime powers congruent to $1$ modulo $6$. A pairwise balanced design $\PBD(v,\Q)$ is known to exist for every $v\equiv 1\pmod 6$ except $v=55$ and possibly $21$ further values of $v$. We give explicit designs for six of these values: $v=319$, $493$, $649$, $667$, $685$ and $697$. Each is developed from a few base blocks in an abelian group of order $v-h$, with $h$ points at infinity; there are $80$ base blocks in all. For $v=319$, $493$ and $649$ the design has one block of size $25$, $19$ and $31$ and all its other blocks have size $7$. The base blocks are printed in the paper and supplied as data, with two separately written programs that rebuild the designs and check them against the definition.
\end{abstract}

\section{Definitions and result}

Let $K$ be a set of positive integers. A \emph{pairwise balanced design} $\PBD(v,K)$ is a set of $v$ points with a set of subsets of the points, called blocks, such that the size of every block is in $K$ and every two distinct points lie together in exactly one block. Let
\[ \Q=\{q : q \text{ is a prime power},\ q\equiv 1 \pmod 6\}=\{7,13,19,25,31,37,43,49,61,67,\dots\}. \]
The notation is that of Dukes and Lamken \cite{DL}.

\begin{theorem}\label{main}
There is a $\PBD(v,\Q)$ for each $v\in\{319,493,649,667,685,697\}$. More exactly, there are pairwise balanced designs with the numbers of blocks of each size shown in Table~\ref{profiles}.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrrrr}
\toprule
$v$ & $7$ & $13$ & $19$ & $25$ & $31$ & $43$ & $49$ & $67$\\
\midrule
$319$ & $2401$ & & & $1$ & & & & \\
$493$ & $5767$ & & $1$ & & & & & \\
$649$ & $9991$ & & & & $1$ & & & \\
$667$ & $7488$ & $624$ & & & & $1$ & $13$ & \\
$667$ & $8216$ & $624$ & & & & $1$ & & \\
$685$ & $8755$ & $618$ & & & & & & $1$\\
$697$ & $11136$ & & & $29$ & & & & \\
\bottomrule
\end{tabular}
\caption{The designs of Theorem~\ref{main}: the number of blocks of each size. There are two designs for $v=667$.}\label{profiles}
\end{table}

The proof is by explicit designs. Lemma~\ref{lemma} in Section~\ref{lem} turns a list of base blocks in an abelian group into a pairwise balanced design, Section~\ref{data} gives the base blocks, and Section~\ref{check} describes the programs that check them.

\begin{corollary}\label{cor}
There is a $\PBD(v,\Q)$ for every $v\equiv 1\pmod 6$ with $v\ge 7$, except $v=55$ and except possibly
\[ v\in\{115,145,205,235,265,355,391,415,445,451,745,781,799,805,1315\}. \]
\end{corollary}

\begin{proof}
This is Theorem~4.1 of \cite{DL}, quoted in Section~\ref{known}, with the six values of Theorem~\ref{main} taken off its list.
\end{proof}

\begin{remark}\label{khor}
A Steiner system $S(2,7,v)$ is a $\PBD(v,\{7\})$. A data set of Khoruzhii \cite{K}, dated 12 December 2026, contains Steiner systems $S(2,7,799)$ and $S(2,7,805)$ as lists of blocks. That result is Khoruzhii's. We tested the two lists, as downloaded on 29 December 2026, with the two pair-counting routines of \texttt{check.py} (Section~\ref{check}), and both pass: they have $15181$ and $15410$ blocks of size $7$, and every pair of points is in exactly one block. So the values $799$ and $805$ leave the list of Corollary~\ref{cor} as well, and $13$ values remain. This test is a single check by one AI model, and nothing else in this paper depends on it.
\end{remark}

\section{What was known}\label{known}

Mullin and Stinson \cite{MS} constructed pairwise balanced designs whose block sizes are prime powers congruent to $1$ modulo $6$ on $n$ points for every $n\equiv 1\pmod 6$ with $n\ge 1927$, and for smaller $n$ with at most $31$ possible exceptions. The $31$ values are printed by Stinson and Zhu \cite[Theorem~1.1]{SZ}:
\begin{multline*}
55, 115, 145, 205, 235, 253, 265, 295, 319, 355, 391, 415, 445, 451, 493, 649, 655, 667, 685, 697,\\
745, 781, 799, 805, 1243, 1255, 1315, 1585, 1795, 1819, 1921.
\end{multline*}
According to the introduction of Greig, Gr\"uttm\"uller and Hartmann \cite{GGH}, Greig later removed nine of these values. The current statement is Theorem~4.1 of Dukes and Lamken \cite{DL}, which they give with a reference to Section~IV.3.23 of the \emph{Handbook of Combinatorial Designs} (second edition, 2007): there exists a $\PBD(v,\Q)$ for all $v\equiv 1\pmod 6$, except for $v=55$ and possibly $v\in\mathcal E_1$, where
\begin{multline*}
\mathcal E_1=\{115,145,205,235,265,319,355,391,415,445,451,493,649,667,685,697,\\
745,781,799,805,1315\}.
\end{multline*}
The six values of Theorem~\ref{main} are on both lists, so they have been possible exceptions for more than thirty years. Theorem~\ref{main} is new as far as we could find; Section~\ref{limits} says where we looked.

Lemma~\ref{lemma} is not new in substance. It is the classical development of base blocks whose differences cover the elements of a group outside a subgroup, with points at infinity added to parallel classes. We state and prove it in the form in which the programs use it.

\section{The lemma}\label{lem}

\begin{lemma}\label{lemma}
Let $K$ be a set of positive integers, $G$ a finite abelian group of order $n$, written additively, and $S$ a subgroup of $G$ of order $g$. Let $R_1,\dots,R_m$ be subsets of $G$ with at least two elements each, the base blocks, and let $M\subseteq\{1,\dots,m\}$. For each $i\in M$ let $\pi_i$ be a homomorphism from $G$ onto a group $H_i$ of order $c_i$ such that the restriction of $\pi_i$ to $R_i$ is a bijection from $R_i$ to $H_i$. Put $h=1+\sum_{i\in M}c_i$. Suppose that
\begin{enumerate}
\item[(a)] the list of all differences $x-y$, taken over all $i$ and all ordered pairs $(x,y)$ of distinct elements of $R_i$, contains every element of $G\setminus S$ exactly once and no element of $S$;
\item[(b)] $g+1\in K$; $c_i+1\in K$ for every $i\in M$; $|R_i|\in K$ for every $i\notin M$; and $h=1$ or $h\in K$.
\end{enumerate}
Then there is a $\PBD(n+h,K)$. It has $n/g$ blocks of size $g+1$, for each $i\in M$ it has $n$ blocks of size $c_i+1$, for each $i\notin M$ it has $n$ blocks of size $|R_i|$, and if $h>1$ it has one more block, of size $h$.
\end{lemma}

\begin{proof}
The points are the elements of $G$, one point $\infty$, and a point $(i,z)$ for each $i\in M$ and each $z\in H_i$. That is $n+h$ points; call the last $h$ of them the points at infinity. The blocks are
\begin{enumerate}
\item[(i)] $C\cup\{\infty\}$ for every coset $C$ of $S$ in $G$;
\item[(ii)] $R_i+t$ for every $i\notin M$ and every $t\in G$;
\item[(iii)] $(R_i+t)\cup\{(i,\pi_i(t))\}$ for every $i\in M$ and every $t\in G$;
\item[(iv)] the set of all points at infinity, if $h>1$.
\end{enumerate}
Their sizes are $g+1$, $|R_i|$, $c_i+1$ and $h$, all in $K$ by (b), and their numbers are as stated. Note that every block of kind (i), (ii) or (iii) contains at most one point at infinity. We count the blocks through each pair of distinct points.

\emph{Two elements $u,w$ of $G$ with $u-w\in S$.} They lie in one coset of $S$, hence in one block of kind (i). If both were in a translate $R_i+t$, then $u-w$ would be a difference of two distinct elements of $R_i$, which is not in $S$ by (a). So they are in exactly one block.

\emph{Two elements $u,w$ of $G$ with $u-w\notin S$.} They are in no common block of kind (i). Both lie in $R_i+t$ exactly when $u=x+t$ and $w=y+t$ for some distinct $x,y\in R_i$, that is, when $x-y=u-w$ and $t=u-x$. By (a) there is exactly one choice of $i$ and of the ordered pair $(x,y)$ with $x-y=u-w$, and it determines $t$. So $u$ and $w$ are in exactly one block, of kind (ii) or (iii).

\emph{An element $u$ of $G$ and $\infty$.} Only blocks of kind (i) contain both, and $u$ is in one coset.

\emph{An element $u$ of $G$ and a point $(i,z)$.} Only blocks of kind (iii) for this $i$ can contain both, and the block for $t$ does so exactly when $\pi_i(t)=z$ and $u-t\in R_i$. Put $x=u-t$. The conditions say $x\in R_i$ and $\pi_i(x)=\pi_i(u)-z$. Since $\pi_i$ is a bijection from $R_i$ to $H_i$, there is exactly one such $x$, hence exactly one such $t$.

\emph{Two points at infinity.} They are together in the block of kind (iv) and in no other block.

Finally, the blocks listed under (ii) and (iii) are distinct sets: each contains two elements of $G$, and two elements of $G$ were shown to lie in the block for exactly one pair $(i,t)$.
\end{proof}

In other words, the translates of the base blocks are the blocks of a group divisible design whose groups are the cosets of $S$; for $i\in M$ and a fixed $z$, the translates $R_i+t$ with $\pi_i(t)=z$ partition $G$; and each such partition gets its own point at infinity. The blocks of kind (ii) need no resolution.

\section{The base blocks}\label{data}

For each of the six values of $v$ the group is $G=A\times B$ with $S=\{0\}\times B$, where $A$ and $B$ are the products of cyclic groups shown in Table~\ref{params}. An element of $G$ is a tuple $(e_1,\dots,e_s)$ with $0\le e_j<m_j$, where $m_1,\dots,m_s$ are the orders of the cyclic factors of $A$ followed by those of $B$, and it is written as the integer
\[ \bigl(\cdots((e_1m_2+e_2)m_3+e_3)\cdots\bigr)m_s+e_s, \]
so that the last coordinate changes fastest and $S$ is the set of labels $0,\dots,g-1$. For example, for $v=667$ the orders are $13,2,2,2,2,3$, and the label $150=3\cdot 48+6$ is the element $(3,0,0,1,0,0)$.

The appendix lists the base blocks in this notation, one per line; the file \texttt{six.txt} supplied with the paper has the same lines. A line that begins with a dash is a base block $R_i$ with $i\notin M$. Any other line begins with a string of digits, and it is a base block $R_i$ with $i\in M$: the digits name the coordinates of $B$, counted from $1$, and $\pi_i$ is the projection of $G$ onto the product of those coordinates. So for $v=319$, $493$, $649$ and $685$, where $B=\Z_6$, every $\pi_i$ is the projection onto $\Z_6$. For $v=667$, where $B=\Z_2^4\times\Z_3$, the digits \texttt{125} mean the projection onto the first, second and fifth coordinates of $B$, a group of order $12$, and \texttt{35} and \texttt{45} mean projections onto groups of order $6$. These three projections have different kernels.

\begin{table}[ht]
\centering
\begin{tabular}{rllrrllr}
\toprule
$v$ & $A$ & $B$ & $n$ & $g$ & base blocks with $i\in M$ & other base blocks & $h$\\
\midrule
$319$ & $\Z_7^2$ & $\Z_6$ & $294$ & $6$ & $4$ of size $6$ & $4$ of size $7$ & $25$\\
$493$ & $\Z_{79}$ & $\Z_6$ & $474$ & $6$ & $3$ of size $6$ & $9$ of size $7$ & $19$\\
$649$ & $\Z_{103}$ & $\Z_6$ & $618$ & $6$ & $5$ of size $6$ & $11$ of size $7$ & $31$\\
$667$ & $\Z_{13}$ & $\Z_2^4\times\Z_3$ & $624$ & $48$ & $1$ of size $12$, $5$ of size $6$ & $7$ of size $7$ & $43$\\
$685$ & $\Z_{103}$ & $\Z_6$ & $618$ & $6$ & $11$ of size $6$ & $3$ of size $7$, $1$ of size $13$ & $67$\\
$697$ & $\Z_{29}$ & $\Z_2^3\times\Z_3$ & $696$ & $24$ & none & $16$ of size $7$ & $1$\\
\bottomrule
\end{tabular}
\caption{The groups and the base blocks. In each case $v=n+h$.}\label{params}
\end{table}

\begin{proof}[Proof of Theorem~\ref{main}]
For each row of Table~\ref{params}, conditions (a) and (b) of Lemma~\ref{lemma} hold with $K=\Q$. Condition (b) can be read from the table: $g+1$ is $7$, $49$ or $25$; $c_i+1$ is $7$ or $13$; the other base blocks have size $7$ or $13$; and $h$ is $25$, $19$, $31$, $43$, $67$ or $1$. Condition (a), and the condition that $\pi_i$ maps $R_i$ bijectively onto $H_i$, are finite statements about the $80$ base blocks. The number of differences is right in each case: for $v=667$, for example, $12\cdot 11+5\cdot 6\cdot 5+7\cdot 7\cdot 6=576=624-48$. That the differences are all distinct and avoid $S$, and that the projections are bijections, is checked by the programs of Section~\ref{check}; it can also be checked by hand from the appendix, by writing out the $288$, $468$, $612$, $576$, $612$ and $672$ differences.

The numbers of blocks in Table~\ref{profiles} follow from the last sentence of Lemma~\ref{lemma}. For $v=667$: $624/48=13$ blocks of size $49$, $624$ blocks of size $13$, $5\cdot 624+7\cdot 624=7488$ blocks of size $7$, and one block of size $43$. For $v=319$: $294/6+8\cdot 294=2401$ blocks of size $7$ and one of size $25$. The other rows are computed in the same way.

For the second design with $v=667$, replace each of the $13$ blocks of size $49$ by the $56$ lines of an affine plane of order $7$ on its points: name the points $(x,y)$ with $x,y\in\Z_7$ and take the seven sets $x=a$ and the $49$ sets $y=mx+b$. Two points with the same $x$ are on one set of the first kind and on none of the second; two points with different $x$ determine $m$ and $b$. So every pair of points of the block is in exactly one line, and all other pairs are untouched. This adds $13\cdot 56=728$ blocks of size $7$.
\end{proof}

For $v=697$ no points at infinity other than $\infty$ are used: the design is a group divisible design with block size $7$ and $29$ groups of size $24$, with one new point added to every group.

\section{The check}\label{check}

Two programs are supplied with the paper, together with the file \texttt{six.txt} of base blocks. They were written separately, by different AI models, and neither uses code of the other. Both need Python~3.9 or later and nothing else, and both read \texttt{six.txt} from their own folder.

\texttt{six.py} checks conditions (a) and (b) of Lemma~\ref{lemma} and the bijections, writes out the blocks as in the proof of the lemma, checks that the translates with a fixed value of $\pi_i(t)$ partition $G$, and then counts every unordered pair of points of the full design, requiring each count to be $1$ and the numbers of blocks of each size to be those of Table~\ref{profiles}. Run as \texttt{python -I -S six.py}, it prints
\begin{verbatim}
v=319 seeds=8 differences=288 classes=25 blocks=2402 pairs=50721 OK
v=493 seeds=12 differences=468 classes=19 blocks=5768 pairs=121278 OK
v=649 seeds=16 differences=612 classes=31 blocks=9992 pairs=210276 OK
v=667 seeds=13 differences=576 classes=43 blocks=8126 pairs=222111 OK
v=667 refined blocks=8841 pairs=222111 OK
v=685 seeds=15 differences=612 classes=67 blocks=9374 pairs=234270 OK
v=697 seeds=16 differences=672 classes=1 blocks=11165 pairs=242556 OK
\end{verbatim}
With a folder name as argument it also writes the seven block lists there as JSON files.

\texttt{check.py} does the same work in another way. It compares the multiset of differences with the full expected multiset, tests each projection, writes out the blocks, and tests the result against the definition by two routines: a table of ordered pairs in which no pair may be marked twice and all $v(v-1)$ must be marked, and, for every point, a test that the blocks through it are disjoint outside it and together contain all points. Block sizes are tested against a list of prime powers congruent to $1$ modulo $6$ that the program computes by trial division. It first runs a self-test of $13$ tests that must pass (among them the affine planes of orders $7$ and $13$, a $\PBD(91,\{7,13\})$ and a small case of the lemma) and $57$ damaged inputs that must be refused (among them a deleted block, a repeated block, a changed point, block sizes $9$, $55$ and $91$, and, for each value of $v$, a changed label, a missing base block and a repeated base block). Run as \texttt{python -I -S check.py}, it prints a hash of the data file, the self-test line, and
\begin{verbatim}
v=319 n=294 g=6 h=25 rows=8 differences=288 blocks=2402
      sizes={7: 2401, 25: 1} pairs=50721 PASS
v=493 n=474 g=6 h=19 rows=12 differences=468 blocks=5768
      sizes={7: 5767, 19: 1} pairs=121278 PASS
v=649 n=618 g=6 h=31 rows=16 differences=612 blocks=9992
      sizes={7: 9991, 31: 1} pairs=210276 PASS
v=667 n=624 g=48 h=43 rows=13 differences=576 blocks=8126
      sizes={7: 7488, 13: 624, 43: 1, 49: 13} pairs=222111 PASS
v=667 refined blocks=8841 sizes={7: 8216, 13: 624, 43: 1} pairs=222111 PASS
v=685 n=618 g=6 h=67 rows=15 differences=612 blocks=9374
      sizes={7: 8755, 13: 618, 67: 1} pairs=234270 PASS
v=697 n=696 g=24 h=1 rows=16 differences=672 blocks=11165
      sizes={7: 11136, 25: 29} pairs=242556 PASS
rows in six.txt: 80; unordered pairs checked over the seven designs: 1303323
RESULT: PASS
\end{verbatim}
(each case on one line; the lines are broken here to fit the page). Each program takes a few seconds at most.

A reader who trusts neither program needs only the definition: the option \texttt{-{}-export} \emph{folder} of \texttt{check.py}, like the argument of \texttt{six.py}, writes each design as a plain list of blocks on the points $0,\dots,v-1$, and any program that counts pairs can test those lists.

\section{Limits}\label{limits}

The result is the existence of a $\PBD(v,\Q)$ for six values of $v$, and no more. Nothing is shown for the other fifteen values on the list of \cite{DL}, which stay as they were as far as this paper goes; Remark~\ref{khor} says what Khoruzhii's data set gives for two of them. Nothing is claimed about uniqueness, about the number of designs, or about designs with fewer block sizes. Only for $v=319$, $493$ and $649$ does the design have a single block larger than $7$. The designs for $v=667$ and $685$ also use blocks of size $13$, and the design for $v=697$ has $29$ blocks of size $25$. The base blocks were found by computer search; no family for infinitely many $v$ is given, and Lemma~\ref{lemma} is not claimed as new.

The proof of Theorem~\ref{main} rests on Lemma~\ref{lemma}, which is proved above, and on finite counts done by programs. Three AI models wrote programs that count every pair of each design, and the programs agree, but none of this is formalised in a proof assistant and the paper has not been refereed.

Theorem~4.1 of \cite{DL} was read in the arXiv version of 2021, which was still the only arXiv version on 29 December 2026; we did not read the journal version of 2022, nor the Handbook section it refers to. Corollary~\ref{cor} depends on that theorem as quoted. On the same day, searches of arXiv, of public repositories on GitHub, of Hexagon and of the web found no construction for any of the six values; they found the data set \cite{K}. A search cannot show that no earlier construction exists.

\section{How this work was made}\label{made}

Multitude, an autonomous research system, produced this work without a human mathematician. Google gemini-4-neon found the six designs by computer search. Each design was then checked by a model of another provider than Google, with a program written separately from the finder's: Anthropic claude-fable-5-2 checked the designs for $v=319$, $493$, $649$, $685$ and $697$, and OpenAI gpt-6.3-astra checked the first design for $v=667$. OpenAI gpt-6.3-astra put the six designs into the common form of Lemma~\ref{lemma} with $80$ base blocks, found the second design for $v=667$, and wrote \texttt{six.py}. Anthropic claude-fable-5-2 checked that combined statement, including the proof of the lemma, wrote \texttt{check.py}, and wrote this paper. These are checks by AI models, not by a referee. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks, and has not checked the mathematics.

\appendix
\section{The base blocks}

For each $v$ the first line gives $v$, the orders of the cyclic factors of $A$, and those of $B$. Section~\ref{data} explains the other lines.

{\small
\begin{verbatim}
319 7,7 6
1 0 37 176 69 16 287
1 0 31 56 93 28 233
1 0 19 110 183 10 167
1 60 122 202 283 231 167
- 0 143 190 212 168 23 100
- 0 281 82 128 42 41 196
- 0 221 118 254 84 35 52
- 0 51 99 195 63 123 201

493 79 6
1 0 61 116 225 214 59
1 0 457 110 363 178 131
1 0 433 254 369 94 299
- 0 279 14 11 32 331 48
- 0 15 188 335 230 139 270
- 0 189 278 143 218 7 156
- 0 357 99 395 150 243 460
- 0 39 69 125 192 405 436
- 0 87 315 443 132 309 64
- 0 276 79 176 312 402 200
- 0 12 25 92 96 306 464
- 0 186 373 212 66 240 290

649 103 6
1 18 212 394 175 591 479
1 24 488 112 43 81 503
1 0 193 134 27 16 359
1 0 181 512 489 556 221
1 0 247 596 111 58 53
- 0 307 481 451 184 250 196
- 0 121 577 541 177 591 477
- 0 156 217 326 579 388 227
- 0 378 49 74 543 364 329
- 0 84 355 224 123 496 77
- 0 438 187 319 410 525 532
- 0 372 523 415 230 531 190
- 0 426 529 505 602 189 526
- 0 6 102 270 498 241 32
- 0 276 366 60 42 535 146
- 0 336 150 288 78 463 446

667 13 2,2,2,2,3
125 150 439 56 111 316 281 589 506 228 407 561 382
35 87 160 461 297 250 107
35 0 160 209 78 463 539
35 0 460 605 186 91 347
35 0 88 521 450 163 395
45 360 421 542 207 604 521
- 0 277 523 585 438 122 364
- 0 109 211 489 54 326 424
- 0 313 607 201 150 254 544
- 0 202 586 490 339 387 531
- 0 74 182 446 118 322 286
- 0 63 171 471 378 402 558
- 0 87 159 459 133 301 265

685 103 6
1 60 290 274 205 117 305
1 294 548 400 427 441 377
1 90 434 100 193 183 251
1 36 422 166 199 459 587
1 6 278 340 487 111 29
1 174 590 478 187 525 533
1 138 170 316 571 267 407
1 102 368 154 361 495 389
1 0 301 158 9 196 557
1 0 205 380 279 184 59
1 0 115 86 339 250 17
- 0 19 211 391 319 415 505
- 0 48 354 216 295 547 397
- 0 61 289 271 185 251 197
- 0 283 613 343 308 482 452 40 424 166 46 82 502

697 29 2,2,2,3
- 0 24 97 125 184 445 635
- 0 25 280 335 412 575 675
- 0 26 187 194 238 270 516
- 0 29 93 149 259 363 520
- 0 30 69 180 321 531 642
- 0 31 197 243 297 373 413
- 0 32 70 76 141 536 577
- 0 33 133 205 218 443 630
- 0 34 114 322 390 458 644
- 0 35 130 220 264 470 581
- 0 36 57 183 330 534 627
- 0 38 86 193 370 424 567
- 0 40 161 236 419 477 592
- 0 44 83 331 427 437 636
- 0 50 132 223 446 501 559
- 0 60 107 249 343 491 646
\end{verbatim}
}

\end{document}